\documentclass[11pt]{amsart}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\newcommand{\F}{\mathbb F_2}
\title[Mesirov--Sweet up to degree 33]{The Mesirov--Sweet property over $\mathbb F_2$ up to degree $33$,\\ with two quotients of degree two up to degree $28$}
\author{David Niedbala Giraudin}
\address{ORCID 0009-0009-1526-1178}
\date{November 7, 2026}
\begin{document}
\begin{abstract}
For a monic polynomial $g\in\F[T]$ of degree $d$, the conjecture of Mesirov and Sweet asserts that there is
$f\in\F[T]$, coprime to $g$ with $\deg f<d$, such that every partial quotient of the continued fraction of
$f/g$ has degree at most $2$. We check by exhaustive computation that this holds for every $g$ of degree
at most $33$. We also check that for every $g$ of degree at most $28$ one can choose $f$ so that all partial quotients
are linear except at most two, which have degree $2$. The computations combine exhaustive enumeration of
fixed degree patterns, explicit certificates for the polynomials not reached by the patterns, and two
separately written enumeration programs whose outputs coincide bit for bit. All programs are provided.
\end{abstract}
\maketitle

\section{Statements}
For $a_1,\dots,a_r\in\F[T]$ let $K(a_1,\dots,a_r)$ denote the continuant, so that
\[
[0;a_1,\dots,a_r]=\frac{K(a_2,\dots,a_r)}{K(a_1,\dots,a_r)}\quad\text{in lowest terms.}
\]
Every pair $(f,g)$ with $g$ monic,
$\gcd(f,g)=1$ and $\deg f<\deg g$ arises from exactly one sequence of non-constant quotients, and
$\deg g=\sum_i\deg a_i$.

\begin{conjecture}[Mesirov--Sweet {\cite{MS87}}; {\cite[Conj.~3.6]{Lau}}]\label{conj:ms}
For every monic $g\in\F[T]$ of degree $d\ge 1$ there is $f$ with $\gcd(f,g)=1$, $\deg f<d$, such that all
partial quotients of $f/g$ have degree $\le 2$.
\end{conjecture}

The bound $2$ cannot be lowered: $T^2+T$ has no admissible $f$ with linear quotients only. For irreducible
$g$ Mesirov and Sweet proved that all quotients can be taken linear \cite{MS87}; for general $g$ the best
known bound grows like $\log d$ \cite{Nie87}. For an admissible $g$ let $k(g)$ be the least number of
quotients of degree $2$ among the $f$ of Conjecture~\ref{conj:ms}.

\begin{theorem}[verified by computation]\label{thm:33}
Conjecture~\ref{conj:ms} holds for every monic $g\in\F[T]$ with $1\le\deg g\le 33$.
\end{theorem}

\begin{theorem}[verified by computation]\label{thm:k2}
For every monic $g\in\F[T]$ with $1\le\deg g\le 28$ one has $k(g)\le 2$.
\end{theorem}

Theorem~\ref{thm:k2} gives Theorem~\ref{thm:33} for $d\le 28$; the degrees $29\le d\le 33$ are treated
separately. Table~\ref{tab:k2} records the number of $g$ with $k(g)=2$.

\section{Method}
\subsection*{Cells} A \emph{cell} is a finite sequence $\pi=(e_1,\dots,e_r)$ with $e_i\in\{1,2\}$ and
$\sum e_i=d$. Since every polynomial of degree $e$ over $\F$ is monic, the cell carries exactly
$\prod_i 2^{e_i}=2^d$ quotient sequences, and we write $I_\pi\subseteq\F[T]$ for the set of their
continuants. The pure cell $(1,\dots,1)$ is the one of Mesirov and Sweet; $k(g)\le j$ if and only if $g$
lies in $I_\pi$ for some cell with at most $j$ entries equal to $2$.

\subsection*{Two enumerations} Program A runs through each cell depth first, appending quotients on the
right and updating the pair $(K(a_1,\dots,a_i),K(a_1,\dots,a_{i-1}))$. Program B was written separately: it
runs through the same sequences in a different order (the first quotient varies fastest) and evaluates the
continuants by the recurrence in the opposite direction. Both mark the images in a bitmap indexed by the
$d$ low coefficients of $g$.

\subsection*{Certificates} For the $g$ outside the union of the cells, an explicit $f$ is produced and then
checked by a third program, which runs the Euclidean algorithm on $(g,f)$ from scratch and verifies
$\deg g=d$, $\deg f<d$, that every quotient has degree $1$ or $2$ (and, for Theorem~\ref{thm:k2}, that at
most two have degree $2$), and that the last non-zero remainder is $1$.

\subsection*{Search for certificates} For $g$ outside the union of the cells, $f$ is searched for by a
meet-in-the-middle procedure resting on two classical identities: for $1\le j<r$,
\[
K(a_1,\dots,a_r)=K(a_1,\dots,a_j)\,K(a_{j+1},\dots,a_r)+K(a_1,\dots,a_{j-1})\,K(a_{j+2},\dots,a_r),
\]
and, in characteristic $2$, $K(a_1,\dots,a_j)K(a_2,\dots,a_{j-1})+K(a_1,\dots,a_{j-1})K(a_2,\dots,a_j)=1$.
Fix a cut degree $c$ ($c=17$ for $d=33$, $c=\lfloor d/2\rfloor$ for $29\le d\le 32$) and a random sample of
$2^{20}$ prefixes $(a_1,\dots,a_j)$ with $\sum_{i\le j}\deg a_i=c$ and all degrees in $\{1,2\}$. For each
prefix put $q=K(a_1,\dots,a_j)$, $q'=K(a_1,\dots,a_{j-1})$, $\rho=K(a_2,\dots,a_j)$,
$\rho'=K(a_2,\dots,a_{j-1})$. The second identity gives $q'\rho\equiv 1\pmod q$, so a suffix with
$V=K(a_{j+2},\dots,a_r)$ of degree $<c$ must be $V=g\rho\bmod q$, and then $U=K(a_{j+1},\dots,a_r)=(g-q'V)/q$.
The candidate is kept when $\deg U=d-c$ and the Euclidean algorithm on $(U,V)$ produces quotients of degree
$1$ or $2$ only and ends with $1$; then $f=\rho U+\rho'V$. If the sample fails, all prefixes at the cuts $c$
and $c+1$ are tried. Certificates are accepted only after the independent check described above, so the
search needs no correctness argument of its own.

\section{Results}
\subsection*{Theorem~\ref{thm:33}} For each $d\in\{29,\dots,33\}$ ten cells with four entries equal to $2$
were drawn at random (they are listed in the ancillary files). Table~\ref{tab:33} gives the size of the
complement of their union and the outcome of the certificate search. Programs A and B produced identical
bitmaps for every $d$, and every certificate passed the independent check. Together with
Theorem~\ref{thm:k2}, this gives Conjecture~\ref{conj:ms} for every $d\le 33$.

\begin{table}[h]\centering
\begin{tabular}{rrrrrc}\toprule
$d$ & not reached by the cells & share & fallback searches & certificates rejected & A$=$B\\\midrule
29 & 2\,015\,190 & 0.375\% & 0 & 0 & yes\\
30 & 4\,020\,219 & 0.374\% & 0 & 0 & yes\\
31 & 8\,051\,860 & 0.375\% & 0 & 0 & yes\\
32 & 16\,187\,206 & 0.377\% & 0 & 0 & yes\\
33 & 32\,430\,306 & 0.378\% & 0 & 0 & yes\\
\bottomrule\end{tabular}
\caption{Ten random cells with four entries $2$ per degree; every $g$ outside their union received a certificate.}\label{tab:33}
\end{table}

\subsection*{Theorem~\ref{thm:k2}} For $d\le 5$ every $g$ has $k(g)\le 1$. For $6\le d\le 28$, program A
covers all $2^d$ polynomials with the cells having at most two entries equal to $2$. The set
$L_1(d)$ of polynomials not reached by the cells with at most one entry equal to $2$ was computed by A
and by B, with identical results, and B produced for each $g\in L_1(d)$ an $f$ with exactly two
quotients of degree $2$, accepted by the independent check. Since $|L_1(d)|=\#\{g:k(g)=2\}$, the counts
in Table~\ref{tab:k2} are exact.

\begin{table}[h]\centering\small
\begin{tabular}{rrr@{\qquad}rrr}\toprule
$d$ & $\#\{g:k(g)=2\}$ & share & $d$ & $\#\{g:k(g)=2\}$ & share\\\midrule
1 & 0 & 0.0000 & 15 & 756 & 0.0231\\
2 & 0 & 0.0000 & 16 & 1\,364 & 0.0208\\
3 & 0 & 0.0000 & 17 & 2\,524 & 0.0193\\
4 & 0 & 0.0000 & 18 & 4\,582 & 0.0175\\
5 & 0 & 0.0000 & 19 & 8\,322 & 0.0159\\
6 & 3 & 0.0469 & 20 & 14\,974 & 0.0143\\
7 & 4 & 0.0312 & 21 & 27\,440 & 0.0131\\
8 & 4 & 0.0156 & 22 & 50\,069 & 0.0119\\
9 & 16 & 0.0312 & 23 & 90\,076 & 0.0107\\
10 & 19 & 0.0186 & 24 & 163\,599 & 0.0098\\
11 & 48 & 0.0234 & 25 & 295\,916 & 0.0088\\
12 & 110 & 0.0269 & 26 & 535\,199 & 0.0080\\
13 & 216 & 0.0264 & 27 & 967\,956 & 0.0072\\
14 & 419 & 0.0256 & 28 & 1\,748\,470 & 0.0065\\
\bottomrule\end{tabular}
\caption{Number of monic $g$ of degree $d$ with $k(g)=2$; all other $g$ have $k(g)\le 1$.}\label{tab:k2}
\end{table}

\begin{remark}
The share of $g$ with $k(g)=2$ decreases for $12\le d\le 28$, from $0.0269$ to $0.0065$, and the ratio
$\#\{g:k(g)=2\}$ between consecutive even degrees is close to $3.27$ for $22\le d\le 28$.
\end{remark}

\noindent\textbf{Question.} Is $k(g)\le 2$ for every monic $g\in\F[T]$? An affirmative answer implies
Conjecture~\ref{conj:ms}.

\section{Ancillary files}
The folder \texttt{anc} contains: \texttt{c\_sources.py}, which writes out the C sources of programs A and B,
of the certificate search, of the checker and of the small-degree enumeration, together with the run scripts
and a description of the file formats; the cell lists \texttt{cells\_d29.csv}, \dots, \texttt{cells\_d33.csv};
the logs of the runs; and \texttt{verif\_ms\_f2.py} (Python with numpy only), which repeats the exhaustive
computation of the counts $\#\{g:k(g)=j\}$, $j=0,1,2$, in degree $18$, $20$ or $22$ (according to a memory
budget set in the file) and checks the samples \texttt{certs\_d28\_two\_insertions.csv} and
\texttt{certs\_d33\_sample.csv} of $10^5$ certificates each, together with a control on corrupted certificates.
Polynomials are written as integers whose binary digits are their coefficients.


\begin{thebibliography}{9}
\bibitem{Lau} A.~G.~B.~Lauder, \emph{Continued fractions and sequences}, PhD thesis, University of London, 1999.
\bibitem{MS87} J.~P.~Mesirov and M.~M.~Sweet, Continued fraction expansions of rational expressions with
irreducible denominators in characteristic~2, \emph{J. Number Theory} \textbf{27} (1987), 144--148.
\bibitem{Nie87} H.~Niederreiter, Rational functions with partial quotients of small degree in their
continued fraction expansion, \emph{Monatsh. Math.} \textbf{103} (1987), 269--288.
\end{thebibliography}
\end{document}